\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb N}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb R}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb Z}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\pdftrailerid{}
\hypersetup{pdfauthor={Peter Graham},
  pdftitle={Density shifts that are not sofic: an answer to a question of Destombes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}

\title{Density shifts that are not sofic: an answer to a question of Destombes}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
Consider the ways to mark cells of the $d$-dimensional integer grid so that
every cube of side $n$, for every $n$, contains at most $n^a$ marked cells.
We prove that this density shift is not sofic for every $d\ge2$ and every
real $a$ with $d-1<a<d$, so no finite set of local rules, even with finitely
many auxiliary colors, enforces the bound. The planar case $a=3/2$ answers a
question of Destombes, who proved that planar density shifts are sofic for
$a<1$ computable from above. Callard, Guillon, Paviet Salomon and Vanier
extended that theorem to $a<d-1$ for every $d\ge2$, so $d-1$ is the threshold
among the exponents below $d$ that are computable from above. The proof hides
many independent pairs of bits, one bit of each pair inside a box and the
other outside, so that the counting rule fails as soon as both bits of a pair
are $1$. There are more pairs than the boundary of the box can keep track of.
The theorem is proved in Lean from the definitions.

This work has not yet been reviewed by experts.
The proofs, Lean formalization and text were produced by AI models from
OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip

\section{Introduction}

A set of configurations on $\Z^d$ over a finite alphabet is a \emph{shift
of finite type} if it is defined by finitely many forbidden finite patterns,
and it is \emph{sofic} if it is the image of a shift of finite type under a
block code, a map that computes the symbol at each cell from the symbols in a
finite window around it, by the same rule at every cell. A sofic shift is
effective, meaning that an algorithm can list a defining set of forbidden
finite patterns, but effective shifts need not be sofic
\cite[Section~2.3]{cgpv}. For real $a>0$ let
\[
  S_a^{(d)}=\bigl\{x\in\{0,1\}^{\Z^d}:\ \text{every cube of side $n$ contains
  at most $n^a$ ones, for all $n\ge1$}\bigr\},
\]
where cubes are translates of $\{0,\dots,n-1\}^d$. This is the \emph{density
shift} of exponent $a$. Destombes \cite[Th\'eor\`eme~4]{destombes} proved that
$S_a^{(2)}$ is sofic for every $a<1$ that is computable from above, that is,
the limit of a computable decreasing sequence of rational numbers. The proof
relies on squares of side $n$ having descriptions shorter than $n$, here the
list of their ones. Destombes asks whether the shift
that forbids more than $N^{1.5}$ ones in a square of side $N$ is sofic
\cite[Question~2]{destombes}, and says that the methods developed there do not
seem to settle this directly in either direction.

\begin{theorem}\label{thm:main}
For every integer $d\ge2$ and every real $a$ with $d-1<a<d$, the density
shift $S_a^{(d)}$ is not sofic.
\end{theorem}

The case $d=2$, $a=3/2$ answers the question in the negative. Callard,
Guillon, Paviet Salomon and Vanier \cite[Theorem~4.14]{cgpv} proved that for
$a<d-1$ every effective shift in $\{0,1\}^{\Z^d}$ with $O(n^a)$ ones in each cube
of side $n$ is sofic. This covers $S_a^{(d)}$ when $a<d-1$ is computable from above.
Indeed, let an algorithm compute rational numbers $q_1\ge q_2\ge\cdots$ with
limit $a$. A cube of side $n$ has more than $n^a$ ones exactly when it has more
than $n^{q_k}$ ones for some $k$, and an algorithm can list the patterns of the
second kind, so $S_a^{(d)}$ is effective (for $d=2$ see
\cite[Remarque~12]{destombes}). Hence $d-1$ is the threshold among the
exponents below $d$ that are computable from above. For $a\ge d$ the rule is empty
and $S_a^{(d)}$ is the full shift. We do not treat $a=d-1$.

Comparing the information inside a box with the size of its boundary is the
usual way to show that a shift is not sofic. Destombes and Romashchenko
\cite[Section~4.2]{dr} apply it to functions $E$ of the pattern in a box, with
partially ordered values, such that each pattern $P$ has a surrounding that
allows only patterns $P'$ with $E(P')\le E(P)$. Gladkov and Mitrofanov
\cite[Theorem~3.15]{gm} state it as a bound on nondeterministic communication
complexity. We use the same principle in Lemma~\ref{lem:glue}. What is
new is Lemma~\ref{lem:tests}, which finds enough information in a shift
defined by counting alone. The difficulty is that a single configuration has
to respect the bound for cubes of every size, while exceeding it in one size
as soon as two hidden bits are both $1$.

\section{Disjointness tests}

Let $S\subset\{0,1\}^{\Z^d}$, let $W=\{o,\dots,o+w-1\}^d$ be a cube of side $w$ on
the diagonal, with $o\in\Z$ and $w$ a natural number, and let $I$ be a finite set. A
\emph{family of $|I|$ disjointness tests across $W$} in $S$ consists of
configurations $Z(x,y)$ for $x,y\in\{0,1\}^I$ such that inside $W$ the
configuration $Z(x,y)$ does not depend on $y$, outside $W$ it does not depend
on $x$, and
\begin{itemize}
\item[(i)] $Z(x,\bar x)\in S$ for every $x$, where $\bar x_i=1-x_i$;
\item[(ii)] $Z(x,y)\notin S$ whenever $x_i=y_i=1$ for some $i\in I$.
\end{itemize}

\begin{lemma}\label{lem:glue}
Let $S\subset\{0,1\}^{\Z^d}$. Suppose that for every natural number $C$ there
are $w$ and a family of more than $Cw^{d-1}$ disjointness tests in $S$ across a cube of side
$w$ on the diagonal. Then $S$ is not sofic.
\end{lemma}

\begin{proof}
Suppose $S$ is sofic. After recoding, $S=\pi(X)$ for a letter-to-letter map
$\pi$ and a shift $X$ over a finite alphabet $B$ that restricts only pairs of
adjacent cells. Take a family of $|I|>2d\,|B|\,w^{d-1}$ tests across a cube $W$
of side $w$ on the diagonal, and for each $x$ choose $Y_x\in X$ with $\pi(Y_x)=Z(x,\bar x)$. The cells of
$W$ adjacent to its complement number at most $2dw^{d-1}$, so they carry at
most $|B|^{2dw^{d-1}}<2^{|I|}$ patterns, and $Y_x$ and $Y_{x'}$ agree on them
for some $x\ne x'$. Exchanging the two, we may assume $x_i=1$ and $x'_i=0$
for some $i$. The configuration equal to $Y_x$ in $W$ and to $Y_{x'}$ outside
satisfies every adjacency rule, so it lies in $X$. Its image is
$Z(x,\overline{x'})$, which therefore lies in $S$. As $x_i=\overline{x'}_i=1$,
this contradicts (ii).
\end{proof}

\begin{lemma}\label{lem:tests}
Let $d\ge2$ be an integer and $a$ a real number with $d-1<a<d$. For every
natural number $C$ there are $w$ and a family of more than $Cw^{d-1}$ disjointness tests in $S_a^{(d)}$ across a cube of side $w$ on the diagonal.
\end{lemma}

Theorem~\ref{thm:main} follows from the two lemmas. We describe the
construction for Lemma~\ref{lem:tests}. Its complete proof is the one in Lean
(Section~\ref{sec:lean}).

\section{The construction}

\paragraph{Outline for $d\ge3$.}
Fix a large integer $m$ and let $E=m^d+1$. The lattice
\[
  \Lambda=\Bigl\{z\in\Z^d:\ E\ \text{divides}\ \textstyle\sum_{i=0}^{d-1}m^iz_i\Bigr\}
\]
has one point in any $E$ consecutive cells of a line parallel to an axis,
and distinct points differ by at least $m$ in some coordinate. Choose a
multiple $M$ of $E$ with $M^{d-a}$ slightly larger than $E$, so that a cube
of side $M$ contains slightly more than $M^a$ points of $\Lambda$. Let $w=\rho E$ for a
large constant $\rho$. Since $d-a<1$, we have $w/M\to0$ as $m\to\infty$.

A \emph{switch} at $X$ is a set of $2^{d-1}$ cells of $X+\{0,1\}^d$. In state
$1$ it consists of the cells $X+\delta$ with $|\delta|=\sum_i\delta_i$ even, in
state $0$ of those with $|\delta|$ odd. The indicator function of state $1$
minus that of state $0$ is
\[
  z\ \longmapsto\ \prod_{i=0}^{d-1}\bigl(\mathbf 1[z_i=X_i]-\mathbf 1[z_i=X_i+1]\bigr).
\]
Its sum over a cube is a product of $d$ factors, and the factor of coordinate
$i$ is $0$ if the $i$-th side of the cube contains both or neither of $X_i$ and
$X_i+1$. Hence a
change of state alters the number of ones in a cube only if the cube contains
exactly one cell of $X+\{0,1\}^d$, and then it alters it by one. We say that
such a cube \emph{splits} the switch. If its side is at least $2$, the cell is
one of its $2^d$ corners. Place a switch at each point of $\Lambda\cap[0,w-1)^d$.
There are at least $(\rho-1)(w-1)^{d-1}$ of them, which exceeds $Cw^{d-1}$ once
$\rho$ is large.

Now let $P$ be an $M$-periodic configuration that has all switches in state $0$
in the window $[0,w)^d$ and elsewhere has ones only at points of $\Lambda$. In the
period $[0,M)^d$ it has no ones where at least two but not all coordinates are
below $w$. Every slice $z_i=c$ of the period holds exactly
$b=\lfloor\frac adM^{a-1}\rfloor$ ones if $c<w$, and at least $b$ plus a positive
constant multiple of $M^{a-1}$ if $c\ge w$. The total is $\lfloor M^a\rfloor$ for odd $d$
and $\lfloor M^a\rfloor-1$ for even $d$. Such a $P$ is obtained by deleting
points of $\Lambda$ evenly.

Let $Z(x,y)$ equal $P$ on $[0,M+w)^d$ and $0$ elsewhere, with the switches in
$W=[M,M+w)^d$ reset to the states $x$ and those in $[0,w)^d$ reset to $y$, or to
$\bar y$ if $d$ is odd (Figure~\ref{fig:support}). Take a cube $Q$ of side $s$
inside the support. If $s\ge w$, then every coordinate is at most $M$ at the
lowest cell of $Q$ and at least $w-1$ at the highest. So $Q$ can split a switch in
$[0,w)^d$ only with its lowest cell and a switch in $W$ only with its highest
cell.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62]
\fill[gray!10] (0,0) rectangle (7,7);
\fill[gray!38] (0,0) rectangle (1.4,1.4);
\fill[gray!38] (5.6,5.6) rectangle (7,7);
\draw (0,0) rectangle (7,7);
\draw[gray] (1.4,0)--(1.4,7) (5.6,0)--(5.6,7) (0,1.4)--(7,1.4) (0,5.6)--(7,5.6);
\draw[very thick] (0.8,0.5) rectangle (6.4,6.1);
\fill (0.8,0.5) circle (3pt) (6.4,6.1) circle (3pt);
\node[left] at (0,0.7) {switches $y$};
\node[right] at (7,6.3) {switches $x$};
\node at (3.5,3.3) {side $M$};
\draw[<->] (0,-0.35)--(1.4,-0.35) node[midway,below] {$w$};
\draw[<->] (0,7.35)--(5.6,7.35) node[midway,above] {period $M$};
\end{tikzpicture}
\caption{The support $[0,M+w)^d$ of $Z(x,y)$ for $d=2$. The two windows are
translates of each other by $(M,M)$. If a square of side $M$ (thick) splits a
switch at its lower left corner, then it splits the translated switch, which has
the same index, at its upper right corner.}
\label{fig:support}
\end{figure}

\emph{Side $M$.} Here $Q$ holds one full period of $P$, up to the changes of
state at its lowest and highest cells. If the lowest cell is $X+(1,\dots,1)$, then
the highest is $X+(M,\dots,M)$, and conversely. So if $Q$ splits a switch at $X$
in $[0,w)^d$, it also splits the translated switch in $W$, which has the same
index $i$, and conversely. In this case $Q$ contains
exactly $\lfloor M^a\rfloor-1+x_i+y_i$ ones, which exceeds $M^a$ precisely when
$x_i=y_i=1$. This gives (ii). If $Q$ splits no switch, it contains at most
$\lfloor M^a\rfloor$ ones.

\emph{Side $M+t$ with $1\le t\le w$.} Divide $Q$ into a cube $Q'$ of side $M$ with
the same lowest cell, $d$ slabs that extend $Q'$ in one direction each, and the
cells beyond $Q'$ in two or more directions. A slab consists of $t$ slices
of a period whose positions are below $w$ modulo $M$, so the slabs add $dbt\le aM^{a-1}t$
ones. The ones in the remaining cells lie in switches, and their number is
$o(M^{a-2})\,t^2$. Since $a>2$, Taylor's theorem gives
\[
  (M+t)^a\ \ge\ M^a+aM^{a-1}t+M^{a-2}t^2 ,
\]
and the last term absorbs the ones in the remaining cells and the changes at the
corners.

\emph{Side $M-t$ with $t\ge1$ small compared with $M$.} The same inequality
holds with $-t$ in place of $t$. Now $t$ slices are missing in each direction, and
the surplus in the slices with $c\ge w$ pays for the points of $\Lambda$ that are
missing in two or more directions and so are subtracted more than once. The last term again absorbs the switches and the rounding in $b$.

\emph{Smaller sides.} If $s<m$, then $Q$ meets at most one switch or one point of
$\Lambda$, and $2^{d-1}\le s^a$ for $s\ge2$. For larger $s$ the count is governed
by the density of $\Lambda$, and $s^d/E$ is below $s^a$ by a constant factor when
$s\le(1-\tau)M$ with $\tau>0$ fixed.

A cube that is not contained in the support can be moved into it without losing
ones, or has side more than $M+w$ and contains at most as many ones as the whole
support. Thus $Z(x,y)$ violates the bound only through a common $1$ of $x$ and
$y$, which gives (i).

\paragraph{The plane.}
For $d=2$ we have $a<2$, and the quadratic term in the lower bound for
$(M+t)^a$ is $c_aM^{a-2}t^2$ with a constant $c_a<1$ (the Lean proof uses
$c_a=(a-1)^2/2$). It is less than $1$ until $t$ reaches the order of
$M^{1-a/2}$, so squares of side close to $M$ need more room. Each switch now has
six cells in two adjacent columns, three in low rows of one column and three in
high rows of the other, with the columns exchanged between the two states. The height of a switch is a
large multiple of $M^{1-a/2}$ and the period holds $\lfloor M^a\rfloor-5$ ones.
One switch in state $1$ adds at most $3$ to a square of side $M$, and a common
$1$ adds $6$ to a suitable one.

\section{Formal verification}\label{sec:lean}

The accompanying Lean~4 development, which uses Mathlib, proves
Theorem~\ref{thm:main} and Lemmas~\ref{lem:glue} and~\ref{lem:tests} from the
definitions. It uses no axioms beyond \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. In the file
\texttt{Challenge.lean} the theorem reads
\begin{verbatim}
theorem not_soficGeneral (d : ℕ) (hd : 2 ≤ d) (a : ℝ)
    (h1 : (d : ℝ) - 1 < a) (h2 : a < d) : ¬ SoficGeneral (S d a)
\end{verbatim}
Here \texttt{S d a} is the set of all \texttt{x : (Fin d → ℤ) → Bool} such that
for every natural number $n\ge1$ and every $u\in\Z^d$ the number of cells of
$\prod_i[u_i,u_i+n)$ with value \texttt{true}, as a real number, is at most
$n^a$. This is $S_a^{(d)}$ with real powers and no computability hypothesis.
\texttt{SoficGeneral T} says that there are a finite alphabet, a finite set of
forbidden finite patterns and a block code with a finite window whose image is
$T$, which is the definition of a sofic shift. A separate theorem
\texttt{not\_sofic} states the result for letter-to-letter images of
nearest-neighbor shifts, and the two notions are proved equivalent. The lemmas
are \texttt{gluing} and \texttt{tests} in the same file. The planar
case $a=3/2$ is stated there as an example.

The results quoted from \cite{cgpv,destombes} for exponents below $d-1$ are not
formalized and Theorem~\ref{thm:main} does not depend on them. The code, with
instructions for checking it, is at

\noindent\url{https://github.com/6/clank-lab/tree/density-shifts-v1/results/density-shifts}

\end{document}